\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={Polynomial wave decay for measurable thick damping},pdfauthor={Christopher D. Long}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathcal N}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\title{Polynomial wave decay for measurable thick damping}
\author{Christopher D. Long}
\date{25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that a bounded measurable nonnegative damping coefficient on
$\R^d$ gives uniform polynomial wave energy decay with one extra derivative
of data if and only if its averages on cubes of some fixed size have a
positive lower bound. This answers Question 2 of Green and Kleinhenz
and includes zero mass. If a positive level set occupies fraction at least
$\eta$ of every such cube, every energy exponent below
$2\eta/(d-1+2\eta)$ works. We also give a logarithmic correction at this
threshold. The main estimate is a polynomial observation inequality on
thin Fourier shells. An imaginary translation selects a Gaussian frequency
cap. Its real boundary values test the original measurable set without
enlargement. The argument gives polynomial stability for every positive
order of the fractional Klein--Gordon equation, answering the polynomial
part of Suzuki's Problem 2.
\end{abstract}
\par\normalsize

\section{The decay question}
Green and Kleinhenz \cite[p.~4, Question 2]{GK} ask whether relative
density implies polynomial wave decay on $\R^d$. We take damping to be
static, $0\le a\le M<\infty$ measurable, and consider
\[
 u_{tt}+Au+a u_t=0,\quad A=-\Delta+m,\quad m\ge0,\quad
 (u,u_t)|_{t=0}=(u_0,v_0).
\]
All unmarked norms are spatial $L^2$ norms. Write
\[
 E(t)=\norm{\nabla u(t)}^2+m\norm{u(t)}^2+\norm{u_t(t)}^2,\qquad
 \N^2=\norm{u_0}_{H^2}^2+\norm{v_0}_{H^1}^2 .
\]
A measurable set $S$ is $(L,\eta)$-thick if
$|Q\cap S|\ge\eta L^d$ on every axis-parallel cube of side $L>0$,
where $0<\eta\le1$. Relative density of $a$ means
$\inf_Q L^{-d}\int_Q a>0$ for some $L$. Equivalently,
\begin{equation}\label{th}
 S=\{a\ge a_0\}\text{ is }(L,\eta)\text{-thick for some }a_0,L,\eta>0 .
\end{equation}
Indeed a mean lower bound $b>0$ allows $a_0=b/2$ and $\eta=b/(2M)$.
The converse follows by integration. Balls and cubes give equivalent
existence conditions by inscribing one in the other.

\paragraph{Two interpretations.}
We state a uniform estimate on the domain of the wave generator.
A different reading, asking for a polynomial rate for each solution with
only finite energy, has a negative answer even with a thick open damping
set. We give both arguments below.
The proof uses the curvature of a thin Fourier shell to control how
much of a function a detector can miss. Its key step is Theorem~\ref{shell}.

\newpage
\begin{thm}\label{main}
In every dimension $d\ge2$, \eqref{th} is equivalent to each of the following conditions.
\begin{enumerate}
\item $\sup_{\N\le1} E(t)\to0$,
\item $E(t)\le C(1+t)^{-\gamma}\N^2$ for some $\gamma>0$ and all data.
\end{enumerate}
More precisely, set $\beta=(d-1)/\eta$, $\theta=2/(\beta+2)$. Then
\begin{equation}\label{endpoint}
 E(t)\le C(1+t)^{-\theta}\log^{2+2\theta}(e+t)\N^2.
\end{equation}
Thus any $0<\gamma<\theta$ works. Constants in \eqref{endpoint} depend
only on $d,m,M,L,\eta,a_0$. No optimal exponent is asserted.
\end{thm}

The estimate is for energy. The corresponding exponent for its square
root is half as large. At zero mass we make no claim about decay of the
$L^2$ displacement. The additional regularity in $\N$ matters even for
very simple open damping sets, as shown in Section~\ref{limits}.

\paragraph{Prior work.}
Inami and Suzuki \cite[arXiv, Theorem 1.7]{IS} established the equivalence of
thickness, logarithmic stability and uniform decay from the generator
domain for positive-mass Klein--Gordon equations of order at least two in
higher dimensions. Suzuki \cite[Theorems 1.1 and 2.1, Problem 2]{Su}
developed the spectral and extrapolation framework and asked whether
thickness gives polynomial stability. Green \cite{G} gives stronger
rates in one dimension. Wunsch \cite{W} obtained polynomial decay with a
periodic open lower bound and positive mass. See also Anantharaman and
L\'eautaud \cite{AL} for the relation to Schr\"odinger control on compact
spaces. The moving-window estimate in \cite{VII} gives integrable energy for a uniform network
of balls, including zero mass. We retain its velocity argument but must
allow a polynomial loss in the stationary estimate.

Green, Jaye and Mitkovski \cite{GJM} give a radius-independent annular
inequality for neighborhoods of geometric control sets. Compare also the
annular estimates of Green and Kleinhenz \cite[Section 3]{GK}, the
two-torus results of Jaye and Sethi \cite{JS} under additional control
and regularity assumptions, and Le Balc'h and Yu \cite{LY} on observability
with thickness at shrinking spatial scales. Our shell has bounded width
in \emph{squared} frequency. We allow polynomial growth in its radius
and observe the exact thick set. This suffices for polynomial decay
without proving lossless Schr\"odinger observability for rough sets.

\section{A polynomial observation inequality on shells}
Use the unitary Fourier transform with phase $-ix\cdot\xi$.
We first record what complex translation buys when the spatial
observation set is only measurable. Replace sets by Borel representatives
throughout, which has no effect on the integrals.
\begin{lem}\label{transport}
Suppose $\norm f=1$, $\widehat f$ has compact support, and
$c-v\cdot\xi\ge0$ there for a real scalar $c$ and vector $v$.
Define
\[
 H=\mathcal F^{-1}(e^{-(c-v\cdot\xi)}\widehat f),\quad
 D=\norm H^2,\qquad P(t)=\frac{1}{\pi(1+t^2)} .
\]
If $\int {\bf1}_S(x-tv)|H(x)|^2\,dx\ge q D$ for every real $t$,
with $0<q\le1$, then
\[
 \int_S |f|^2\ge (D/2)^{1/q}.
\]
\end{lem}
\begin{proof}
For each $x$ use the entire function
\[
 F_x(z)=(2\pi)^{-d/2}\int e^{ix\cdot\xi}e^{iz(c-v\cdot\xi)}
                  \widehat f(\xi)\,d\xi .
\]
It is bounded in the closed upper half-plane by the $L^1$ Fourier norm
times the normalization factor. We have $F_x(i)=H(x)$ and
$|F_x(t)|=|f(x-tv)|$. Put $w_x(t)={\bf1}_S(x-tv)$,
$p_x=\int w_x P\,dt$. For every $B>1$,
\begin{equation}\label{one}
 |H(x)|^2 B^{p_x}\le\int |F_x(t)|^2 B^{w_x(t)}P(t)\,dt .
\end{equation}
Indeed use the submean inequality for $\log(|F_x|^2+\varepsilon)$ after
mapping the disk by $z=i(1+\zeta)/(1-\zeta)$. The boundary measure is
$P(t)\,dt$ and bounded convergence applies at fixed $\varepsilon>0$.
Add $p_x\log B$, apply the arithmetic--geometric mean inequality on the
boundary and let $\varepsilon\downarrow0$. This includes $H(x)=0$.

Integrate \eqref{one}. Convexity under $|H|^2 dx/D$ and the assumed
translated bounds give a lower bound $D B^q$ on the left.
Translation at fixed $t$ and Tonelli give exactly
$1+(B-1)\int_S |f|^2$ on the right. Set $B=(2/D)^{1/q}$.
Then $\int_S |f|^2\ge1/(B-1)\ge1/B$.
\end{proof}

\begin{thm}\label{shell}
Let $S$ be $(L,\eta)$-thick. Take $h>0$, $R\ge0$ and
$q=\eta-dLh/2>0$. If
\[
 \operatorname{supp}\widehat f\subset
 \{\xi:R^2-2h^2\le|\xi|^2\le R^2\},
\]
then, with $C_d\ge1$ depending only on dimension,
\begin{equation}\label{sample}
 \norm f^2\le \left[C_d(1+R/h)^{d-1}\right]^{1/q}\int_S|f|^2 .
\end{equation}
\end{thm}
\begin{proof}
Normalize $\norm f=1$. For $k\in\R^d$ put
\[
 \psi_k(\xi)=\frac{R^2+|k|^2-2k\cdot\xi}{h^2}
 =\frac{R^2-|\xi|^2+|\xi-k|^2}{h^2},\quad
 H_k=\mathcal F^{-1}(e^{-\psi_k}\widehat f),\quad D(k)=\norm{H_k}^2 .
\]
The second expression makes $\psi_k$ nonnegative on the support.
The first is affine in $\xi$ as required by Lemma~\ref{transport}.
Take a global maximizer $k_*$ of $D$, which is positive, smooth and
tends to zero at infinity. Write $D_*=D(k_*)$.

\paragraph{Mass of a cap.}
For every allowed $\xi$ the ball $B(\xi,h)$ lies in
$U=\{k:\big||k|-R\big|\le3h\}$, since $R-|\xi|\le\sqrt2 h$.
Throughout that ball $\psi_k(\xi)\le3$. Thus
\[
 |U|D_*\ge\int_U D(k)\,dk\ge e^{-6}|B(0,h)|,\qquad
 |U|\le C'_d h(R+h)^{d-1}.
\]
The volume bound follows by subtracting the volumes at radii $R+3h$
and $(R-3h)_+$. Consequently $D_*\ge c_d(1+R/h)^{-(d-1)}$.

\paragraph{Spread of the same cap.}
At the maximizer,
\[
 0\ge\Delta_k D(k_*)=\int
 \left(\frac{16|\xi-k_*|^2}{h^4}-\frac{4d}{h^2}\right)
 e^{-2\psi_{k_*}(\xi)}|\widehat f(\xi)|^2\,d\xi .
\]
In particular $g(x)=e^{-ik_*\cdot x}H_{k_*}(x)$ satisfies
$\norm{\nabla g}\le\sqrt d\,h\norm g/2$. Demodulation is essential.

\paragraph{Thickness at every translate.}
For any translate $S'$ of $S$, average
$\int_{S'} |g(x+z)|^2dx$ over $z\in[-L/2,L/2]^d$ with normalized
measure. The result is at least $\eta\norm g^2$ by thickness.
The difference between this average and the integral at $z=0$ is bounded by
\[
 \sup_{z\in[-L/2,L/2]^d} 2\norm g\norm{g(\cdot+z)-g}
 \le\sqrt d L\norm g\norm{\nabla g}\le(dLh/2)\norm g^2 .
\]
Hence Lemma~\ref{transport} applies with $c=(R^2+|k_*|^2)/h^2$,
$v=2k_*/h^2$ and $H=H_{k_*}$. Substitution gives \eqref{sample}.
\end{proof}

\paragraph{An alternative selection argument.}
The same polynomial power, with a different dimensional coefficient
in $q=\eta-O_d(Lh)$, follows without maximizing. On the region $U$
above, let $G(k)=\norm{\nabla(e^{-ik\cdot x}H_k)}^2$. For each
frequency $\xi$ in the shell, retain the ball $B(\xi,h)$ in the
denominator and integrate the numerator over all of $\R^d$. This gives
\[
 \frac{\int_U|\xi-k|^2 e^{-2\psi_k(\xi)}\,dk}
      {\int_U e^{-2\psi_k(\xi)}\,dk}
 \le h^2
 \frac{\int_{\R^d}|z|^2 e^{-2|z|^2}\,dz}
      {\int_{|z|\le1}e^{-2|z|^2}\,dz}
 =:C''_d h^2.
\]
The radial factor cancels before integration against $|\widehat f|^2$.
After cross multiplication and integration we have
$\int_U G\le C''_d h^2\int_U D$.
At least half of the $D(k)\,dk$ mass on $U$ therefore has
$G(k)\le 2C''_d h^2D(k)$. Some such $k$ also has
$D(k)\ge\int_U D/(2|U|)$, by averaging over the good set.
This checks that the spread and mass bounds can hold simultaneously
even for spectral data dispersed among many caps.

\section{From shells to a stationary estimate}
We include the fractional Klein--Gordon operators at the same time.
Use either of the following rows, and set $A=\phi(-\Delta)$,
$\ell(r)=\log(e+r)$ for $r\ge0$.
\[
\begin{array}{c|c|c|c}
 \phi(y)&\text{range}& b & \kappa\\ \hline
 y+m & m\ge0 & \beta & 0\\
 (1+y)^{s/2} & s>0 & 2\beta/s & (4/s-2)_+
\end{array}
\qquad \beta=(d-1)/\eta .
\]
Put $\nu=b+2\kappa$, $j=\beta+4$ and $W(r)=(1+r)^\nu\ell(r)^j$.

\begin{lem}\label{station}
Assume \eqref{th}. For every $\lambda\in\R$ and $w\in D(A)$,
\begin{equation}\label{st}
 \norm w^2\le C W(|\lambda|)
 \left(\norm{(A-\lambda^2)w}^2+\norm{\sqrt a\,w}^2\right).
\end{equation}
\end{lem}
\begin{proof}
Write $r=|\lambda|$. First take $r^2\ge\phi(0)$ and define
$y_*=\phi^{-1}(r^2)$. For smaller $r$ use $y_*=0$.
Set $h=h_0/\ell(r)$ where $0<h_0\le\min(1/2,\eta/(dL))$.
Let $P$ be the frequency projection onto
$\big||\xi|^2-y_*\big|\le h^2$, a shell of Theorem~\ref{shell}
with $R=\sqrt{y_*+h^2}$. In the first row $R\le C(1+r)$ and in the
second $R\le C_s(1+r)^{2/s}$. Since
$q\ge\eta/2$ and $1/q-1/\eta\le C/\ell(r)$, we obtain
\begin{equation}\label{close}
 \norm{Pw}^2\le C(1+r)^b\ell(r)^\beta\norm{{\bf1}_S Pw}^2 .
\end{equation}
Indeed raising $1+R/h$ to the excess exponent
$(d-1)(1/q-1/\eta)$ costs a bounded factor since
$\log(1+R/h)\le C\ell(r)$.

Off this projection, monotonicity gives
\[
 |\phi(|\xi|^2)-r^2|\ge c h^2(1+r)^{-\kappa}.
\]
For the linear symbol the bound holds with $c=1$. For the fractional
symbol integrate the derivative over length $h^2$ from $y_*$ toward the
frequency in question. On this interval $1+y$ is comparable to
$1+y_*$, and $\phi'(y)\ge c_s(1+r)^{-\kappa}$. Below the spectral bottom
the gap can only increase. Thus
$\norm{(I-P)w}\le C h^{-2}(1+r)^\kappa\norm{(A-r^2)w}$.
Use $\norm{{\bf1}_S Pw}\le a_0^{-1/2}\norm{\sqrt a\,w}+\norm{(I-P)w}$
in \eqref{close}. Squaring the off-shell cost supplies the four additional
logarithmic powers in \eqref{st}.
\end{proof}

\section{Dissipation and zero mass}
In both rows write
\[
 E(t)=\norm{A^{1/2}u(t)}^2+\norm{u_t(t)}^2,\qquad
 \N_A^2=\norm{u_0}^2+\norm{Au_0}^2+\norm{v_0}^2+\norm{A^{1/2}v_0}^2 .
\]
In the first row $\N_A$ is equivalent to $\N$.
\begin{lem}\label{decay}
Under \eqref{th} and \eqref{st}, for $T>2$ and $K\ge1$,
\begin{equation}\label{split}
 E(T)\le C\left(\frac{W(K)}{T}+\frac1{K^2}\right)\N_A^2 .
\end{equation}
\end{lem}
\begin{proof}
Put $v=u_t$. On $D(A^{1/2})\times L^2$ with the graph norm, the
undamped group exists by spectral calculus, including at zero since
$|\sin(t\sqrt y)/\sqrt y|\le |t|$ for $y\ge0$. Damping is a bounded
perturbation, so the generator domain remains
$D(A)\times D(A^{1/2})$. For data there, energy differentiation gives
$E'=-2\norm{\sqrt a\,v}^2$. The time derivative solves the same system
with energy data $(v_0,-Au_0-av_0)$. Approximation in the energy space
on finite intervals gives its integrated identity as well. Hence
\begin{equation}\label{diss}
 \sup_{t\ge0}\big(E(t)+\norm{v_t(t)}^2+\norm{A^{1/2}v(t)}^2\big)
 +\int_0^\infty(\norm{\sqrt a\,v}^2+\norm{\sqrt a\,v_t}^2)\,dt
 \le C\N_A^2 .
\end{equation}
No derivative of the spatial multiplier occurs.

Take $\chi(t)=\zeta(t)\zeta(T+1-t)$ with $0\le\zeta\le1$ smooth,
zero on $(-\infty,1/4]$ and one on $[3/4,\infty)$. On the whole time
line, extending by zero as necessary, we have in distributions
\[
 V=\chi v,\qquad (\partial_t^2+A)V=G=-\chi a v_t+2\chi'v_t+\chi''v .
\]
The cutoff derivatives have uniformly bounded size and support of
bounded measure. By $a^2\le Ma$ and \eqref{diss},
\[
 \int_\R(\norm G^2+\norm{\sqrt a\,V}^2)\,dt\le C\N_A^2,\qquad
 \int_\R\norm{\partial_t V}^2\,dt\le C T\N_A^2 .
\]
Take the unitary time Fourier transform. Testing against $D(A)$ gives
$(A-\lambda^2)\widehat V=\widehat G$ weakly for every $\lambda$ by
compact time support. In fact $\widehat V(\lambda)\in D(A^*)=D(A)$,
since the pairing with $A$ on test vectors is represented by
$\widehat G(\lambda)+\lambda^2\widehat V(\lambda)\in L^2$.
On $|\lambda|\le K$ apply \eqref{st} and use that multiplication by
$\sqrt a$ commutes with the time transform. On the complement use
$1\le\lambda^2/K^2$. Plancherel, followed by \eqref{diss} on $[0,1]$,
gives
\begin{equation}\label{kin}
 \int_0^T\norm v^2\,dt\le C\big(W(K)+T/K^2\big)\N_A^2.
\end{equation}

For potential energy we need
\begin{equation}\label{form}
 \norm w^2\le C_0\left(\norm{A^{1/2}w}^2+\norm{\sqrt a\,w}^2\right)
 \qquad(w\in D(A^{1/2})).
\end{equation}
This is immediate with a positive gap. In the massless case, for
$w_Q$ the mean on a cube of side $L$,
\[
 \eta|Q||w_Q|^2\le2\int_{S\cap Q}|w|^2+2\int_Q|w-w_Q|^2 .
\]
Use the cube Poincar\'e inequality with constant $L^2/\pi^2$ and sum
over a tiling. This proves \eqref{form}.

Now $J=\operatorname{Re}\langle v,u\rangle+\norm{\sqrt a\,u}^2/2$
satisfies $J'=\norm v^2-\norm{A^{1/2}u}^2$. In particular
$|J(0)|\le C\N_A^2$, and by \eqref{form}
\[
 J(T)\ge -C_0\norm v^2-\frac{\norm u^2}{4C_0}
          +\frac{\norm{\sqrt a\,u}^2}{2}
 \ge -C_0\norm v^2-\tfrac14\norm{A^{1/2}u}^2\ge-C\N_A^2
\]
at the terminal time. Thus $TE(T)\le\int_0^T E
=2\int_0^T\norm v^2+J(0)-J(T)$ by monotonicity. Apply \eqref{kin}.
\end{proof}

\paragraph{Optimization.}
For large $T$ choose $K=(T/\ell(T)^j)^{1/(\nu+2)}\ge1$.
Since $\ell(K)\le\ell(T)$, both terms in \eqref{split} are bounded by
$C T^{-2/(\nu+2)}\ell(T)^{2j/(\nu+2)}$. Bounded times follow from
energy contraction. In the first row $\nu=\beta$ and
$2j/(\nu+2)=2+2\theta$, which proves \eqref{endpoint}.

\begin{cor}\label{frac}
Let $d\ge2$, $s>0$, $A=(1-\Delta)^{s/2}$. Under \eqref{th}, for any
\[
 0<\alpha<\left[2+\frac{2(d-1)}{s\eta}
                      +2(4/s-2)_+\right]^{-1},
\]
the damped evolution maps $H^s\times H^{s/2}$ to $H^{s/2}\times L^2$
with norm at most $C_\alpha(1+t)^{-\alpha}$.
\end{cor}
\begin{proof}
Take square roots of the second-row estimate and absorb the logarithm.
Here the energy is the squared target norm and $\N_A$ is equivalent
to the domain norm. For the generator $\mathcal A(u,v)=(v,-Au-av)$,
$\mathcal A^{-1}(f,g)=(-A^{-1}(g+af),f)$ is bounded from the energy
space into that domain. Thus the estimate gives polynomial stability in
the convention of \cite{Su}. This answers the second bullet of Problem~2
there. The first bullet about exponential stability is separate.
\end{proof}

\section{Necessity and the choice of data space}\label{limits}
\paragraph{Failure of thickness.}
If relative density fails, choose cubes $Q_n$ of side $n$ and centers
$x_n$ with $\int_{Q_n}a\le1/n$. Take fixed nonzero Schwartz velocity
with Fourier support in a compact annulus away from zero, normalize
the data $(0,v_0)$ to unit domain norm and translate by $x_n$.
For any fixed $T$ the free velocity is a translate of a uniformly
Schwartz family for $0\le t\le T$, for either symbol. Hence
$\int_0^T\norm{\sqrt a\,v_{\rm free}}^2dt\to0$ by the supremum bound
inside $Q_n$ and the tail bound outside. The difference between damped
and free solutions solves the damped equation with zero data and forcing
$-a v_{\rm free}$. Its energy square root is at most
$\int_0^T\norm{a v_{\rm free}}dt=o(1)$ by the forced energy inequality.
The free energy is a fixed positive constant independent of $n,T$.
Thus the supremum at each $T$ stays bounded below, completing
Theorem~\ref{main} and proving necessity also in Corollary~\ref{frac}.

\paragraph{Why one cannot simply use all finite-energy data.}
For $d\ge2$ put $a={\bf1}_{\{|x_2|\ge1\}}$. This is thick with $L=4$
and $\eta=1/2$. For a nonzero smooth compactly supported $\varphi$
inside the undamped strip and the ordinary wave symbol, set
\[
 U_N(t,x)=N^{-1}e^{iN(x_1-t)}\varphi(x-te_1).
\]
Its velocity is undamped. The wave residual is exactly
$N^{-1}e^{iN(x_1-t)}(m-\sum_{j=2}^d\partial_j^2)\varphi(x-te_1)$.
The energy tends to $2\norm\varphi^2$ uniformly in time and the
initial $H^1\times L^2$ norm stays bounded. The exact damped solution
with these data differs in energy norm by $O(T/N)$ at any fixed $T$.
Consequently no uniform rate tending to zero holds on this weaker
data ball. In fact some fixed finite-energy data have no polynomial rate.
For each integer $j\ge1$ the operators taking the initial state to
$n^{1/j}(\nabla u(n),\sqrt m\,u(n),u_t(n))$, $n\ge1$, have unbounded
norms. For each integer bound the set of data obeying that bound for
all $n$ is closed with empty interior by linearity. Baire's theorem
applied to all bounds and all $j$ gives the assertion. Real and imaginary
parts permit the same conclusion for real data.

\paragraph{Example of a rate.}
If $d=2$ and $\eta=1/2$, then $\beta=2$. The estimate is
$O((1+t)^{-1/2}\log^3(e+t))$ for energy on the unit data ball,
so every power strictly below $1/2$ works.

\paragraph{Scope.}
No spatial interior is needed. For example, put a product of scaled
positive-measure nowhere dense compact sets inside each integer unit cube,
varying its position independently in each cube. With common positive
volume this gives thickness at side two and no ball even modulo null
sets. The argument leaves open the optimal decay rate for the full
measurable class, in particular whether the integrable energy estimate
of \cite{VII} extends to it.

\paragraph{Provenance.}
This eighth paper is self-contained. ChatGPT generated the arguments
and text under the contributor's direction. The
\href{https://github.com/long-mathematics/aging-oscillators}{repository}
records additional checks and comparisons. Numerical checks using Python,
NumPy and SciPy play no role in the proof. No formal verification or
external peer review is claimed.

\end{document}